\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{tikz,needspace}
\definecolor{ink}{HTML}{164E62}
\definecolor{seam}{HTML}{A53A23}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Arbitrarily sparse perturbations can destroy spin-glass order},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, spin glass, site overlap, induced subgraphs, Gibbs uniqueness}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\atanh}{artanh}
\DeclareMathOperator{\dist}{dist}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\allowdisplaybreaks[1]
\tikzset{every picture/.append style={line width=0.6pt}}
\title{\bfseries Arbitrarily sparse perturbations\\can destroy spin-glass order}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{\small December 2026\quad\href{https://doi.org/10.5281/zenodo.25860300}{\nolinkurl{https://doi.org/10.5281/zenodo.25860300}}}
\begin{document}
\maketitle

\begin{abstract}
Consider the zero-field Gaussian Edwards--Anderson model on finite induced subgraphs of the cubic lattice with free boundaries. Given \(0<\eta<1\), at every sufficiently low fixed positive temperature we construct pairs in which adding sites takes the disorder-averaged squared site overlap from at least \(1-\eta\) to a quantity tending to zero. For any function \(f\) tending to infinity we can add at most \(f(N)\) sites to an \(N\)-site graph along a sequence of sizes tending to infinity. A bounded allowance cannot produce this change. Both graphs are connected, have maximum degree three and occupy a positive fraction of a common cube with uniformly bounded holes. The added sites have degree two and their minimum separation tends to infinity. All old bonds are retained. Completing a loop with one site lowers the disorder average of its squared terminal correlation at low temperature. Long chains of such loops control whether the overlaps of large blocks agree in sign. In a separate infinite construction, at any prescribed fixed minimum separation and sufficiently low positive temperature, the smaller graph breaks spin-flip symmetry and the larger one has a unique Gibbs state almost surely.
\end{abstract}

\section{Order under inclusion}

If two spin glasses have the same bonds on a large common set of sites, how many sites must be added to change whether they order? The answer for induced subgraphs of \(\mathbb Z^3\) depends sharply on whether the number of additions can grow.

We use the zero-field Edwards--Anderson model \cite{EA}. A graph on lattice sites is induced if it contains every nearest-neighbor edge between its sites. All graphs are chosen before the disorder. On a finite graph \(G=(V,E)\) the spins are signs with free-boundary weight
\[
 \exp\Big(\beta\sum_{xy\in E}J_{xy}\sigma_x\sigma_y\Big),
 \qquad 0<\beta<\infty ,
\]
where the bonds on undirected edges are independent standard Gaussians. In a pair \(A\subset B\) we sample the bonds on \(B\) and restrict to \(A\). In particular, no edge between old sites changes. Write \(\ang{\cdot}\) for thermal expectation and \(\E\) for disorder expectation. Given all bonds, sample \(\sigma,\tau\) independently from the same Gibbs law. With \(q_x=\sigma_x\tau_x\) and \(R_D=|D|^{-1}\sum_{x\in D}q_x\), set
\begin{equation}\label{eq:Q}
 R=R_V,\qquad Q(G)=\E\ang{R^2}
   =\frac1{|V|^2}\sum_{x,y\in V}\E\ang{\sigma_x\sigma_y}^{\,2}.
\end{equation}
We count every site. We identify graphs with their site sets when taking cardinalities or set differences. A subcubic graph has maximum degree at most three. Separations between sites are in the ambient maximum norm unless stated otherwise.

\begin{theorem}[Finite pairs]\label{th:finite}
For every \(0<\eta<1\), every sufficiently large fixed finite \(\beta\) depending on \(\eta\), and every function \(f\colon\mathbb N\to\mathbb R\) tending to infinity, there exist deterministic finite connected induced subcubic graphs \(A_j\subset B_j\) in \(\mathbb Z^3\), with \(|A_j|\to\infty\), such that
\[
 Q(A_j)\ge 1-\eta,\qquad Q(B_j)\longrightarrow0,\qquad
 |B_j\setminus A_j|\le f(|A_j|).
\]
Each added site has exactly two neighbors, both in \(A_j\). The minimum separation between added sites tends to infinity. There are common containing lattice cubes \(\Lambda_j\) of growing side length and a constant \(C<\infty\) independent of \(j\) such that
\[
 |A_j|\ge |\Lambda_j|/C,\qquad
 \max_{z\in\Lambda_j}\dist_\infty(z,A_j)\le C.
\]
Both bounds then hold for \(B_j\) as well.
\end{theorem}

The allowance need not be monotone. Inclusion is within each pair. Neither the locations of the new sites nor the graphs are sampled from a dilution model.

\begin{proposition}[Bounded additions]\label{prop:bounded}
For any nonempty finite induced pair \(A\subset B\) in \(\mathbb Z^3\), with \(k=|B\setminus A|\) and \(J\) standard Gaussian,
\begin{equation}\label{eq:bounded}
 Q(B)\ \ge\ \left(\frac{|A|}{|B|}\right)^2
     Q(A)\,\big(\E e^{-4\beta|J|}\big)^{6k}.
\end{equation}
In particular \(k\) must diverge for the separation in Theorem~\ref{th:finite}.
\end{proposition}
\begin{proof}
Extend the old Gibbs law by independent fair spins on the new sites. If \(S\) is the sum of the absolute values of the new bonds, the density of the new law relative to this extension is at least \(e^{-2\beta S}\), including the effect of normalization. Use the two-replica bound \(e^{-4\beta S}\) on the nonnegative observable \(R_A^2\). The old bonds are independent of \(S\), which involves at most \(6k\) bonds. Keeping just the old pairs in \eqref{eq:Q} gives \eqref{eq:bounded}.
\end{proof}

On an infinite graph a Gibbs state has the prescribed conditional distribution on each finite set given its exterior, including the interactions across the boundary. We say that spin-flip symmetry is broken if some Gibbs state differs from its global spin reversal.

\begin{theorem}[Infinite pair]\label{th:infinite}
Fix an integer \(s\ge2\). For every sufficiently large fixed finite \(\beta\) depending on \(s\), there are deterministic connected infinite induced subcubic graphs \(A\subset B\) in \(\mathbb Z^3\) such that, almost surely for the common disorder, \(A\) breaks spin-flip symmetry and \(B\) has a unique Gibbs state. The sites of \(B\setminus A\) have degree two and mutual separation at least \(s\).
\end{theorem}

Here \(s\) stays fixed, and we make no density assertion for this infinite pair. The graphs in both theorems may depend on the temperature.

\subsection*{How one site changes the comparison}
Contucci, Unguendoli and Vernia \cite[\S2]{CUV} found a change of sign for a mixed pressure derivative on a six-site graph with binary couplings. For a different observable, Pei \cite[Theorem~1]{Chord} showed that adding a Gaussian chord between the poles of a cycle can lower the mean squared correlation between two other sites at low positive temperature. We need a change achievable by adding a site while keeping every old lattice edge. Completing a path between the poles does this. Section~\ref{sec:local} computes the loss and a fourth moment that controls sums of weak interactions.

In Theorem~\ref{th:finite} the two graphs share \(h\) large blocks of equal size. If each block orders individually, the signs of their overlaps still matter. Many independent connections between each pair of blocks favor agreement in the sense of Chan's linear positivity theorem \cite[Theorem~3]{Chan}. The construction of ordered induced subgraphs in the accompanying supplement \cite{Net} implements such connections at many scales. Section~\ref{sec:chambers} gives the inputs we need. We change only the last scale, putting \(h^2\) loops in series in each connection. Just \(h\) missing sites per connection create an exponential ratio between the two mean squared transmissions of a chain. We choose the number of connections so that before insertion the combined variance for each block pair is large and the third-moment error is negligible. After insertion even the sum of the second moments over all last-scale connections tends to zero. We then enlarge the blocks to respect \(f\) (Section~\ref{sec:finite}).

The infinite argument changes every connection of a different graph. Here the question is whether local influence can travel arbitrarily far. We first prove that suitable graphs order for a whole weak neighborhood of a Gaussian interaction law (Section~\ref{sec:weak}). We then realize an interaction in that neighborhood by a finite lattice network whose completed version transmits so little that boundary influence is summable (Sections~\ref{sec:edge} and~\ref{sec:unique}). Section~\ref{sec:root} passes to an infinite pair.

\section{The cost of completing a path}\label{sec:local}

For a finite zero-field network with two terminals write \(U\) for their isolated thermal correlation. By simultaneous spin reversal the marginal weight at signs \(u,v\) is proportional to \(1+Uuv\), or equivalently to \(\exp(Kuv)\) with \(K=\atanh U\). We call \(U\) the transmission and \(K\) the dimensionless interaction. Summing a common junction spin multiplies transmissions in series, and multiplying weights adds interactions in parallel \cite[\S III, (3.1)]{CE}. These identities hold in every exterior attached only at the terminals. A piece attached at only one site contributes a constant.

Take two paths of the same length \(n\ge2\) between two poles, disjoint except for their ends. Mark one terminal on each, \(k\) edges from the first pole, \(1\le k<n\). In version 0 leave just these arms. In version 1 include a third path of length \(m\ge2\) between the poles with fresh interior. Deleting an interior site of the third path leaves version 0 as far as the transmission is concerned (Figure~\ref{fig:loop}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,x=0.83cm,y=0.7cm]
\foreach \x/\name in {0/Interrupted,8/Complete}{
 \begin{scope}[xshift=\x cm]
 \draw[ink,line width=1pt] (0,1.5)--(-2.45,0)--(0,-1.5)--(2.45,0)--cycle;
 \fill[ink] (-2.45,0) circle (2.6pt) node[left,black] {\(u\)};
 \fill[ink] (2.45,0) circle (2.6pt) node[right,black] {\(v\)};
 \fill (0,1.5) circle (2.3pt) node[above] {pole};
 \fill (0,-1.5) circle (2.3pt) node[below] {pole};
 \draw[line width=0.9pt] (0,1.5)--(0,.48) (0,-1.5)--(0,-.48);
 \fill (0,.48) circle (1.7pt) (0,-.48) circle (1.7pt);
 \node at (0,-2.7) {\name};
 \end{scope}}
\draw[seam,line width=1.1pt] (8cm,.48)--(8cm,-.48);
\fill[seam] (8cm,0) circle (2.7pt);
\draw[seam,dashed] (0,0) circle (2.7pt);
\end{tikzpicture}
\caption{Two arms transmit between \(u\) and \(v\). The broken path has two free tails. Inserting one site joins the tails and competes with the arms in deciding the pole product. Lines can stand for paths.}
\label{fig:loop}
\end{figure}

\begin{lemma}[Two moments of a loop]\label{lem:loop}
At fixed \(n,k,m\), write \(U_i\) for the transmission between the marked terminals in version \(i\). There are constants \(0<c_0<c_1\) such that, as \(\beta\to\infty\),
\begin{equation}\label{eq:loop}
 \beta\E(1-U_i^2)\longrightarrow c_i,\qquad
 \beta\E(1-U_i^4)\longrightarrow \tfrac43 c_i.
\end{equation}
\end{lemma}

\begin{proof}
We use the two kinds of low-temperature fluctuations in \cite[\S\S3--4]{Chord} and the Gaussian ground-state tie calculation of \cite[\S4]{Circuits}. We give the argument for the added path and both moments.

Identify spin patterns modulo global reversal. On a connected graph their scores \(S_a=\sum_e J_e\sigma_e^a\), with \(\sigma_e^a\) the endpoint product, have distinct coefficient vectors in the discrete cube. For an even sign observable \(F\), and each unordered pair \(a,b\), put \(D=(S_a-S_b)/2\) and let \(p_D\) denote its density. For \(r=2,4\),
\begin{align}
 \lim_{\beta\to\infty}\beta\E(1-|\ang F|^r)
 &= I_r\sum_{\{a,b\}:\ F(a)\ne F(b)}
 p_D(0)\,\Prob(a,b\text{ maximize}\mid D=0),\label{eq:ties}\\
 I_r&=\int_{\mathbb R}(1-|\tanh z|^r)\,dz,\qquad
 I_2=2,\quad I_4=8/3.\notag
\end{align}
Indeed, partition according to the two highest scores and integrate at \(D=z/\beta\), retaining the independent orthogonal Gaussian coordinates. No three distinct vertices of a cube are collinear, so a third tie at \(D=0\) is null. Where \(a,b\) maximize at the tie, only these two patterns survive in the limit, with ratio \(e^{2z}\). Thus the limiting absolute mean is \(|\tanh z|\) for differing signs and one otherwise. Elsewhere the pair indicator vanishes eventually. On that indicator the thermal mass outside the leader is at most the number of patterns times \(e^{-2|z|}\), so the bounded density gives an integrable majorant for fixed graph. This proves \eqref{eq:ties} by dominated convergence. The integrals follow on setting \(w=\tanh z\).

Take \(F=\sigma_u\sigma_v\). Write the density and survival function of \(|J|\) as
\[
 f_0(x)=\sqrt{2/\pi}\,e^{-x^2/2},\qquad S(x)=\int_x^\infty f_0(z)\,dz\quad(x\ge0).
\]
The signed minimum of a path is its least bond magnitude times the product of all bond signs. On either arm its density is
\[
 h(y)=\tfrac n2 f_0(|y|) S(|y|)^{n-1}.
\]
Let \(W_0=0\), let \(W_1\) be the signed minimum of the third path, and let \(h_i\) be the density of an arm's signed minimum plus the independent \(W_i\). Given the pole product \(p=\pm1\), a maximizing path satisfies every bond when its sign product equals \(p\), and otherwise breaks just a least bond. The constrained maximum is therefore a common constant plus \(p\) times the sum of the signed minima. This gives two contributions to the sum in \eqref{eq:ties}.

\emph{Same pole product.} One arm must break a bond and have equal minima on opposite sides of its terminal. The added path alone cannot change \(F\) at fixed \(p\). For each of \(k(n-k)\) unordered pairs on the arm the half score difference is, up to sign, the difference of their magnitudes. Its density at zero with both minimal at \(x\) is \(f_0(x)^2S(x)^{n-2}\,dx\). The arm sign forces \(p\) to be its opposite. By symmetry, the probability the other paths select this \(p\) is \(\int_x^\infty h_i(y)\,dy\) for either sign. Counting both arms gives
\[
 2k(n-k)\int_0^\infty f_0(x)^2S(x)^{n-2}
           \int_x^\infty h_i(y)\,dy\,dx .
\]

\emph{Opposite pole products.} The half score difference is now the sum of the signed minima. At a tie each terminal changes relative to the first pole exactly when its arm's minimum is on the first \(k\) edges. These positions are independent and uniform even at fixed signs and minimum values. Exactly one changes with probability \(2k(n-k)/n^2\). The contribution is thus
\[
 \frac{2k(n-k)}{n^2}\int_{\mathbb R}h(y)h_i(y)\,dy .
\]
For these density calculations one may partition by signs and the unordered minimizing pair in the first case, and by signs and the minimizing indices in the second. The indicated score difference is linear on each piece. Additional equalities are null on the tie hyperplane, including a specified bond being zero since either type of tie involves at least two bonds. Both sides of each tie have been integrated once.

Multiplying the sum by \(I_2\), interchanging integrals and using evenness gives
\begin{equation}\label{eq:coefficient}
 \frac{c_i}{4k(n-k)}=\int_0^\infty h_i(y)g(y)\,dy,\qquad
 g(y)=\int_0^y f_0(x)^2S(x)^{n-2}\,dx+\frac{2}{n^2}h(y).
\end{equation}
The derivative for \(y>0\) is
\[
 g'(y)=\frac{f_0(y)S(y)^{n-2}}n\big(f_0(y)-yS(y)\big)>0,
\]
since \(f_0(y)=\int_y^\infty x f_0(x)\,dx\). The even density \(h\) decreases strictly with \(|y|\). Translating it by any nonzero value decreases its mass in every centered interval of positive finite length, as is seen by differentiating that mass in the translation. Since \(W_1\ne0\) almost surely, \(h_1\) puts strictly less mass in each such interval than \(h_0\). Integrating the increasing bounded \(g\) against the absolute-value laws proves \(c_1>c_0>0\). The ratio \(I_4/I_2\) gives the second assertion.
\end{proof}

\section{Ordered blocks connected at separated sites}\label{sec:chambers}

We recall the parts of the construction in \cite[theorem \emph{Order after equal subdivision} and its proof]{Net} that will stay fixed. We need its estimates in a graph that still contains interactions at all larger scales. A bound on \(Q\) for isolated blocks would leave this point unsettled.

\subsection{Random contacts in an arbitrary spin law}

For disjoint nonempty site sets \(D,E\) in a finite spin system, start with any probability on its configurations. Add \(M\) interactions \(g\sigma_x\sigma_y\) to its exponent, with independent copies of a centered real \(g\) with finite third absolute moment and independent uniform endpoints in \(D\times E\), sampled with replacement. Take all these choices independent of the base law. Hereafter \(\E\) includes auxiliary randomness when present. For \(v^2=M\E g^2>0\), the lemma \emph{Random contacts} in \cite{Net} gives
\begin{equation}\label{eq:contacts}
 \E\ang{(R_D R_E)_-}\le D_{\rm Ch}(v)+C M\E|g|^3,\qquad z_-=\max(0,-z).
\end{equation}
Here \(D_{\rm Ch}(v)=1\) for \(u=\log v<32\) and \(D_{\rm Ch}(v)=\min(1,(8\log u+17)/u)\) otherwise.

Indeed, for the vector \(z(\sigma)=(\sigma_x\sigma_y)_{D\times E}/\sqrt{|D||E|}\) the inner product of two replica vectors is \(R_D R_E\). This is the pair-product representation in \cite[\S12.5, after Lemma~12.12]{Survey} and \cite[\S5.1, (14)]{Chan}. Averaging the random endpoints gives one increment covariance \(\E g^2\,z(\sigma)\cdot z(\tau)\). The lemma compares bounded two-replica tests with the corresponding Gaussian tilt \(\exp(vG\cdot z)\), \(G\) standard Gaussian, to error \(C M\E|g|^3\) for tests bounded by one. See also Chan \cite[\S8.1, (23)]{Chan} for replacement on prescribed pairs. Chan's linear positivity theorem \cite[Theorem~3, p.~8, (11)--(12)]{Chan} bounds the expected negative inner product by \(D_{\rm Ch}(v)\) for two independent samples conditional on this same normalized tilt of any finite prior on the closed unit ball. Here the prior is the push-forward of the fixed spin law and all vectors have norm one.

\subsection{Logical graphs and their physical edges}\label{sec:mesh}

For a logical graph \(H\), let \(H[L]\) replace each edge by \(L\) edges with disjoint fresh interiors. Unless specified, sizes and distances in the construction are logical. Spin calculations are always on the physical graph \(H[L]\). For Gaussian bonds put \(t=\beta/L\). We fix
\[
 d=2.8,\qquad 1+\frac{\log3}{\log(2\cdot509/500)}<p<d.
\]
Choose \(0<\theta\le10^{-3}\) so small that
\[
 \nu=(1-4\theta)/p,\qquad
 q=\frac{(1+2\theta)[3\theta+(1+2\theta)^9]}{\nu}
 \quad\text{satisfy}\quad (1+2\theta)q<d .
\]
Here \(q\) is a growth exponent, distinct from the site variables \(q_x\). All geometric constants below are independent of \(L\ge1\) and of sufficiently large \(t\).

The construction in \cite[\emph{Chambers with protected sockets}]{Net} constructs chambers with degree-two sites called sockets. At the bottom let
\[
 l=\lceil t^{3/8}\rceil,\quad s_0=l^2,\quad n_0=s_0^2 .
\]
Use an \(s_0\) by \(s_0\) array of five-cycles. Four sites of each cycle face the four compass directions, and the fifth is a socket. Join facing sites in adjacent cycles. Each mesh has \(5n_0\) logical sites and \(7n_0-2s_0\) logical edges. It has at least \(Ln_0\) physical sites and physical diameter \(O(Ls_0)\). The number of physical sites is the same in every mesh.

For \(i\ge1\) a level-\(i\) chamber has \(m_i\) children of level \(i-1\) and \(M_i\) labelled contacts between each unordered pair. Set
\[
 n=n_{i-1},\qquad m_i=M_i=\lceil n^\theta\rceil,\qquad
 n_i=m_i n,\qquad k(i)=\lceil\nu\log_T n\rceil .
\]
Here \(T>1\) is a fixed integer from the wire construction below, and \(n_i\) counts all sockets, including used ones. We have \(n^{1+\theta}\le n_i\le n^{1+2\theta}\). A contact joins one socket in each child by a wire with a straight path on either end. Its interior is fresh. The two paths divide \(\lceil c_* t\log M_i\rceil\) logical edges as evenly as possible, each getting at least \(t\) for large \(t\). We specify \(c_*\) in Section~\ref{sec:ordinary}.

We use the following wire estimates from \cite[\emph{Balls and the order of construction}, \emph{Balls at arbitrary centers}]{Net}. There are deterministic subcubic wires \(W_a\), \(a=0,1,\ldots\), with two terminals of degree at most two. Their sizes are at most \(A_0T^{pa}\), terminal distances at least \(T^a\), and intrinsic logical balls at most \(C(1+r)^d\) at all centers. Their isolated physical transmissions \(U\) satisfy \(\E U^2\ge 1/2\). The wire for level \(i\) is \(W_{k(i)}\), so
\begin{equation}\label{eq:wire}
 |W_{k(i)}|\le A_1 n^{1-4\theta},\qquad
 \dist(\text{terminals})\ge n^\nu,\qquad A_1=A_0T^p.
\end{equation}
Each occurrence has independent bonds. We use these Gaussian wires unchanged in Section~\ref{sec:finite}. Section~\ref{sec:weak} returns to their induction for a different law.

\subsection{Protection of sockets and volume costs}\label{sec:protection}

For \(i\le10\) the level-\(i\) units are squares of \(l\) by \(l\) sockets partitioning each mesh. For \(i>10\) use whole level-\((i-10)\) chambers as units. The units are nested. Allow at most one endpoint of levels \(\ge i\) combined in each level-\(i\) unit. A chosen endpoint at level \(i\) marks its whole \(i\)-unit. A socket is free through level \(j\) if it lies in no unit marked by levels \(\le j\).

Each child supplies \(P_i=(m_i-1)M_i\le4n^{2\theta}\) endpoints at level \(i\). Writing \(u_i\) for a unit size in sockets, one has
\begin{equation}\label{eq:f}
 u_i/n\le n^{-8\theta},\qquad f_i=P_i u_i/n\le4n^{-6\theta},
 \qquad F_*=\sum_{i\ge1} f_i=o(1)\quad(t\to\infty).
\end{equation}
Indeed \(u_i\le\sqrt n\) at the first ten levels and \(1-(1+\theta)^{-9}\ge8\theta\) thereafter. At most a fraction \(\sum_{i\le j}f_i\) of a level-\(j\) chamber's sockets are marked through \(j\). Thus feasible assignments exist by choosing from free sockets successively from the bottom up and marking each new unit. The degree bound holds because no socket is used twice.

Each contact adds \(O(A_1n^{1-4\theta}+t\log n)\) logical vertices and edges. Dividing by the number of sockets and summing gives the upper bound
\begin{align}
 G_*&=C\sum_{i\ge1}\frac{P_i}{n_{i-1}}
      \big(A_1 n_{i-1}^{1-4\theta}+t\log n_{i-1}\big)\notag\\
 &\le C'\big(A_1 n_0^{-2\theta}+t n_0^{-1+2\theta}\log n_0\big)=o(1).
 \label{eq:G}
\end{align}
Both sums use \(n_{i-1}\ge n_0^{(1+\theta)^{i-1}}\). Hence a chamber has at most \(6n_i\) logical sites. The fraction of physical sites outside bottom meshes is at most \(G_*\), enlarging its constant if needed, since every added edge costs \(L-1\) subdivision sites and the meshes supply at least \(L\) sites per socket.

\subsection{Averaging in the full graph}\label{sec:loss}

Take a uniform feasible assignment of all labelled endpoints. For one sibling pair at level \(i\), freeze all other assignments. The two sets \(D,E\) of child sockets free through level \(i-1\) are now fixed, each of size at least \((1-F_*)n\). In either child there are at most
\[
 H_i\le 1+\sum_{k=i}^{i+9}P_k\le 41 n^{3\theta}
\]
frozen endpoints of levels \(\ge i\), omitting absent levels. Each term counts endpoints from the relevant child or ancestor. Levels \(\ge i+10\) together supply at most one by protection of the level-\(i\) ancestor. We used \(2(1+2\theta)^9<3\).

The remaining \(M_i\) pairs have the independent uniform law on \(D\times E\) conditioned on feasibility, since every feasible completion has equal weight. Lower conflicts have already been excluded. A new endpoint can conflict with a frozen endpoint of level \(\ge i\) or another fresh one in its \(i\)-unit. For a test in \([0,1]\) the conditioning cost is therefore at most
\begin{equation}\label{eq:condition}
 \frac{2M_i(H_i+M_i)u_i}{(1-F_*)n}\le C n^{-4\theta}.
\end{equation}
We sum out the contact interiors before applying \eqref{eq:contacts}. Once the effective interactions are independent of assignments and of the remaining bonds, freezing all except this pair's interactions leaves a fixed base spin law. This is why the argument applies even in the presence of larger-scale contacts.

For a level-\(j\) block \(C\) write \(r_C\) for the sum of the overlap signs on sockets free through \(j\), divided by \(n_j\), including marked sockets in the denominator. In particular, for children \(C,C'\) at our chosen pair,
\(r_C r_{C'}=R_D R_E |D||E|/n^2\).
Suppose the effective interaction \(g_i\) at each contact is symmetric and satisfies
\begin{equation}\label{eq:moment}
 \sqrt{M_i\E g_i^2}\ge c M_i^\gamma,\qquad M_i\E|g_i|^3\le C M_i^{-\gamma}
\end{equation}
for fixed \(\gamma>0\). Then \eqref{eq:contacts} and \eqref{eq:condition} imply
\begin{equation}\label{eq:loss}
 \E\ang{(r_C r_{C'})_-}\le e_i
 = C'\big((\log M_i)^{-1/2}+ M_i^{-\gamma}+n^{-4\theta}\big).
\end{equation}
The exponent \(1/2\) here simply bounds \(\log\log v/\log v\) by a constant times \((\log v)^{-1/2}\).

For child values \(r_1,\ldots,r_m\) let \(P,N\) be the sums of their positive and absolute negative parts. As in \cite[\S\S5.2--5.3, (16)--(19)]{Chan},
\begin{equation}\label{eq:combine}
 \frac1m\sum_a|r_a|-\left|\frac1m\sum_a r_a\right|
 =\frac{2\min(P,N)}m
 \le\frac2m\sqrt{\sum_{a<b}(r_a r_b)_-}.
\end{equation}
The sum under the root is \(PN\). Jensen's inequality gives an expected loss at most \(\sqrt{2e_i}\), uniformly in the number of children. New marks cost at most \(f_i\). Average over blocks and telescope within the same full graph. The total cancellation cost is \(O((\log t)^{-1/4})\), uniformly in depth, since
\(\log M_i\ge\theta(1+\theta)^{i-1}\log n_0\).

To include all sites, let \(K\) denote a physical edge interaction, initially \(\beta J\). Removing that edge leaves finite log odds \(2b\) of its endpoint product, independent of \(K\). The product mean with the edge present is \(\tanh(K+b)\). Thus if
\begin{equation}\label{eq:path}
 \sup_b \E\sech^2(K+b)\le 1/(Lt),
\end{equation}
the averaged probability of different overlap signs across an edge is at most \(1/(2Lt)\). The Gaussian density gives \eqref{eq:path} since \(2/\sqrt{2\pi}<1\). In each bottom mesh both the socket mean and the physical mean differ from a fixed overlap sign in expected absolute value by \(O(s_0/t)\), by taking paths inside the mesh. This also gives the starting absolute mean for telescoping. Since meshes have equal size, going from the top free sum back to all sockets costs at most \(F_*\), and including the remaining physical sites costs at most \(2G_*\). For the set \(U\) of top free sockets, \(|R_U|\ge |r_{\rm top}|\). Consequently
\begin{equation}\label{eq:global}
 \E\ang{1-|R|}+\E\ang{1-|R_U|}
 \le C\left(s_0/t+F_*+G_*+\sum_i\sqrt{2e_i}\right)
 =O((\log t)^{-1/4}).
\end{equation}
The same estimate holds up to a factor two for the two squared deficits. An assignment attaining at most the average sum exists, chosen before drawing bonds.

\subsection{The ordinary Gaussian contacts}\label{sec:ordinary}
For \(r=2,3\) put \(a_r=\E|\tanh(\beta J)|^r\). A change of variables and dominated convergence give
\[
 -\beta\log a_r\longrightarrow
 \kappa_r=\frac1{\sqrt{2\pi}}\int_{\mathbb R}(1-|\tanh z|^r)\,dz,\qquad
 0<\kappa_2<\kappa_3.
\]
Fix \(1/\kappa_3<c_*<1/\kappa_2\). The contact has
\[
 \tanh g_i=U\prod_{j=1}^{u}\tanh(\beta J_j),\qquad
 u=L\lceil c_*t\log M_i\rceil=c_*\beta\log M_i+O(\beta),
\]
where the wire transmission \(U\) is independent of the path bonds. A fresh sign centers \(g_i\), and \(\E g_i^2\ge a_2^u/2\). Reserve \(u_0=L\lfloor t\rfloor\ge\beta/2\) path edges. Their absolute effective interaction is at most \(\beta\min_{j\le u_0}|J_j|\), with uniformly bounded third moment. Indeed \(S(x)/f_0(x)=\int_0^\infty e^{-xy-y^2/2}\,dy\le 1/f_0(0)\), so \(S(x)\le e^{-f_0(0)x}\). Using \(\atanh(xy)\le y\atanh x\) for \(0\le x,y<1\) on the remaining product gives \(\E|g_i|^3\le C a_3^{u-u_0}\). The strict inequalities for \(c_*\) imply \eqref{eq:moment}, with the \(O(\beta)\) errors in the powers affecting only constants.

\subsection{From ball bounds to a common subdivision}\label{sec:grid}
For any finite simple subcubic logical graph \(H\) with
\begin{equation}\label{eq:growth}
 |B_H(x,r)|\le C(1+r)^d\qquad(x\in H,\ r\ge0)
\end{equation}
in graph distance, we use \cite[theorems \emph{Dense placement} and \emph{Equal routing in three dimensions}]{Net}. Since \(d<3\), the former gives a map \(\psi\) into the lattice points of \([0,m]^3\), \(m+1\asymp |H|^{1/3}\), with steps at most one in maximum norm on edges, fibers of size at most \(F\) and every box point within \(F\) of an image. The integer \(F\) depends only on \(C,d\). With
\begin{equation}\label{eq:L}
 M_{\rm grid}=32(F\cdot101^3+1),\qquad L=40 M_{\rm grid},
\end{equation}
the latter realizes \(H[L]\) as an induced subgraph of \(\mathbb Z^3\). Its degree hypothesis is at most six and \(M_{\rm grid}\) is even.

In that routing, each original vertex, called an anchor, lies within \(2M_{\rm grid}\) of \(2M_{\rm grid}\psi(x)\). Write \(m'=M_{\rm grid}\). As in the proof of \cite[\emph{Dense induced graphs in cubic boxes}]{Net}, take the containing cube
\[
 [-2m'-L,\,2m'm+2m'+L]^3.
\]
Indeed each subdivision site is within \(L\) of an anchor. Clamping a point to \([0,2m'm]^3\), rounding to the \(2m'\)-grid and then using coverage by the images puts an anchor within \(6m'+L+2m'F\). The cube has \(O(|H|)\) lattice sites and there are \(|H|\) distinct anchors. Thus both coverage and density survive deletion of any subset of subdivision sites as long as all anchors remain.

\section{Separating the overlaps at the last level}\label{sec:finite}

\subsection{Replacing the top contacts}

Use the ordinary construction through level \(J-1\), writing \(n=n_{J-1}\). The chambers internal to every wire are left unchanged. In the outer graph take just \(h\) children at level \(J\), with \(M\) contacts between each pair. For now require
\begin{equation}\label{eq:caps}
 h,M\le n^\theta,\qquad N=h^2\le t\log n.
\end{equation}
We will choose \(J\) last. A top contact consists of a straight tail of \(\lceil t\rceil\) logical edges at each socket, the ordinary \(W_{k(J)}\), and, between one tail and the wire, a chain of \(N\) cells.

A cell is a logical four-cycle with one diagonal. The diagonal endpoints are the poles, and the other two vertices are the transmission terminals. Follow each cell by a logical edge to the next cell or out of the chain. Thus each terminal has at most one incident edge outside its cycle, and every pole has degree three. Use the socket rules of Section~\ref{sec:protection}. The resulting complete logical graph is simple, connected and subcubic.

After equal subdivision, a cell has arms of length \(2L\), with the terminals at \(k=L\), and a third path of length \(L\). The larger graph \(B\) keeps all paths. In \(A\) delete the midpoint site of the diagonal path of one cell per group of \(h\) consecutive cells, partitioning each chain into \(h\) such groups. The two remaining tails on that path leave the transmission of the two arms unchanged.

\subsection{A routing length independent of the temperature}\label{sec:topgrowth}

We check \eqref{eq:growth} for the complete logical graph before choosing \(L\). A top contact has terminal distance at least \(n^\nu\). Including the chain, it adds \(O(A_1n^{1-4\theta}+t\log n)\) vertices and edges by \eqref{eq:caps}. The total added at the top divided by \(hn\) is
\begin{equation}\label{eq:topmass}
 O\big(A_1n^{-2\theta}+t n^{-1+2\theta}\log n\big).
\end{equation}
In particular the logical size is at most \(6hn\) for large \(t\) by \eqref{eq:G}, with the top cost included. The physical fraction in top contact interiors obeys \eqref{eq:topmass} too, since the children have at least \(Lhn\) physical sites altogether.

For clarity, consider the ball count from the proof of \emph{Order after equal subdivision} in \cite{Net} with these contacts. For \(r\ge1\) take \(i\) least with \(n_{i-1}^{\nu}>2r\), extending the ordinary sequence as necessary. If \(i>J\), use \(6hn\le6n^{1+\theta}\) and \(2r\ge n^\nu\), with \((1+\theta)/\nu<d\).

If \(i=1\), then \(2r<n_0^\nu<s_0<t\). A ball meeting a mesh can meet just one, and cannot reach a chain or wire through a tail. Paths through the center between visited mesh points can be shortened to stay in the mesh by erasing excursions along tails. The mesh portion thus projects into a square of side \(4r+1\), giving \(O((1+r)^2)\) sites. This square meets at most \(C(1+r/l)^2\) first-level units. Each has at most one endpoint of any level, so tails add \(O(r(1+r/l)^2)=O((1+r)^2)\) since \(r<l^2\).

For \(1<i\le J\), write \(n'=n_{i-1}\le(2r)^{(1+2\theta)/\nu}\). A ball meets at most one level-\((i-1)\) chamber since a traversal of a contact of level \(\ge i\) has length \(>2r\). The chamber costs at most \(6n'\). At levels \(i\) to \(i+9\) at most \(41(n')^{3\theta}\) contacts are incident to it, and each costs at most \(C(n')^{(1+2\theta)^9}\) sites. Indeed \(t\le(n')^{2/3}\) and the top counts only decreased. This gives \(O((1+r)^q)\) in all. Above these levels there is at most one further incident contact by protection of the level-\(i\) ancestor. For a center at a free socket this last contact is impossible since it would mark a unit containing that socket. In particular the free-socket bound with exponent \(q\) uses no internal wire geometry.

It remains to count a single exceptional contact, including the case of a ball missing all relevant chambers. A chain contributes \(O(1+r)\). Projection onto the successive cell indices is Lipschitz within the chain with bounded fibers, and a path from the center either stays inside or last enters at one of two ends. The same bound holds for straight tails. The part in a wire is covered by two intrinsic radius-\(2r\) balls at its terminals if there is a visited point outside it, by taking the last entrance on paths through the center. Otherwise it is an intrinsic wire ball. The wire estimates in Section~\ref{sec:mesh} finish \eqref{eq:growth} uniformly in \(L,t,h,M,J\).

We may now fix the even \(L\) of \eqref{eq:L} once for this growth constant. Route the complete graph and delete the designated sites in that copy. The subgraph on the remaining sites is induced and connected, since the two arms still connect the poles and the tails are attached. Every removed site had exactly two neighbors, both retained. All anchors survive, so Section~\ref{sec:grid} gives the required cubes.

\subsection{Keeping the additions far apart}

For any fixed routed layout, choose independently one candidate midpoint uniformly from each group of \(h\) cells. Put \(r_0=\lfloor h^{1/6}\rfloor\). For any two candidates in distinct groups at distance at most \(r_0\), the bad event that both are chosen has probability \(h^{-2}\). It is jointly independent of all events on disjoint groups. At most
\[
 b=2h(2r_0+1)^3
\]
other events share one of its groups, by counting candidate sites in ambient boxes. For large \(h\), \(e h^{-2}(b+1)<1\), so the symmetric Lov\'asz local lemma gives a choice with no bad event. Indeed with \(x=1/(b+1)\) each bad probability is at most \(x(1-x)^b\). Conditional on avoiding any set of other events it stays at most \(x\), by induction on the size of that set. First condition on the nonneighbors, then use the chain rule and the induction hypothesis to bound the cost of avoiding the neighbors by \((1-x)^{-b}\). The probability of avoiding all events is therefore positive.

Fix such a choice deterministically for each layout. Its dependence on the layout will have no effect on the effective contact laws.

\subsection{Two scales of interaction strength}

Call a cell and its following edge a unit of the chain. Let \(a,b\) now denote the isolated transmission second moments of the interrupted and complete units respectively. Choose \(\beta=Lt\) large enough for the estimates above and for Lemma~\ref{lem:loop} at these fixed lengths. The following edge gives the same strictly positive factor in both second moments. Thus \(0<b<a<1\). In particular the complete transmission is nonzero with positive probability, as is also seen by taking the bonds positive. Put
\begin{equation}\label{eq:M}
 \lambda=\log(a/b)>0,\qquad
 M=\left\lceil b^{-N}e^{-\lambda h/2}\right\rceil,\qquad N=h^2.
\end{equation}
At fixed \(\beta,L,h\), we can increase \(J\) until \eqref{eq:caps} holds and \(f(k)\ge hM\binom h2\) for every \(k\ge hn\). There are exactly \(hM\binom h2\) insertions, and \(|A|\ge hn\). Choose \(J\) tending to infinity with \(h\).

Let \(g_A,g_B\) be the dimensionless effective interactions of a top contact. In either graph \(\tanh g\) is the product of the transmissions of its two tails, the wire and the \(N\) units. Conditional on any layout the effective interactions for different contacts use disjoint bonds. Their laws are symmetric by a fresh tail sign. Products in series commute, and every contact in \(A\) has exactly \(h\) interruptions. Consequently the conditional law in each graph is the same product law for every layout, independent also of the remaining bonds. The subdivision makes all physical lengths exact. Thus after summing out contact interiors we may sample the interactions independently of the endpoint lists, even though our choice of separated sites used those lists.

The tails have a fixed positive squared transmission in expectation, and the wire contributes at least \(1/2\). Hence
\[
 M\E g_A^2\ge c_{\beta,L} M a^h b^{N-h}
 \ge c_{\beta,L} e^{\lambda h/2}.
\]
Write \(b_3\) for the third absolute transmission moment of a complete unit. Then \(0<b_3<b\) since the absolute transmission is strictly below one. Reserve one physical tail edge and use the convexity bound on \(\atanh\) from Section~\ref{sec:ordinary}. Dropping factors bounded by one gives
\begin{equation}\label{eq:two}
 \begin{aligned}
 M\E|g_A|^3&\le \E|\beta J_e|^3\, M b_3^{N-h}\longrightarrow 0,\\
 h^2 M\E g_B^2&\le \E|\beta J_e|^2\,h^2 M b^N\longrightarrow 0 .
 \end{aligned}
\end{equation}
Indeed \(M b^N=e^{-\lambda h/2}+O(b^N)\), and \((b_3/b)^{h^2}\) dominates any exponential in \(h\).

\subsection{The two all-site overlaps}

In \(A\), take a uniform feasible layout. All the lower pair estimates of Section~\ref{sec:loss} apply in the full system. The counts of frozen endpoints have only decreased, and after the integration just described the top interactions and their endpoints can be frozen when varying a lower pair. For a top sibling pair, \eqref{eq:contacts} and \eqref{eq:condition} bound the expected negative product of its two free sums by
\[
 e_{\rm top}=D_{\rm Ch}\big(\sqrt{M\E g_A^2}\big)
            + C M\E|g_A|^3+C n^{-4\theta}=o(1).
\]
The loss in \eqref{eq:combine} is at most \(\sqrt{2e_{\rm top}}\) in expectation, with no growing factor in \(h\). Using \eqref{eq:global} for the lower-level costs and \eqref{eq:topmass} for the last level yields
\[
 \E\ang{1-|R|}_A\le C(\log t)^{-1/4}+o(1)
\]
as \(h\) tends to infinity at fixed \(L,t\). Since \(1-R^2\le2(1-|R|)\), take \(t\) sufficiently large in terms of \(\eta\), then \(h\) sufficiently large. For each such \(h\) some deterministic layout has \(Q(A)\ge1-\eta\).

For \(B\), keep that layout. Let \(X\) be the squared mean overlap on the union of the full physical children, including every lower contact. They have equal size since all their contact counts, lengths and wire copies are fixed. The absolute difference \(|X-R^2|\) is at most four times the fraction of top interiors, hence \(o(1)\). Integrate these interiors and set one effective interaction at a time to zero. With \(T_e\) the sum of the two replicas' spin products on that endpoint pair, the first derivative of \(\ang X\) in the interaction is its covariance with \(T_e\). The second derivative is
\[
 \ang{(X-\ang X)(T_e-\ang{T_e})^2},
\]
bounded in absolute value by 16. Independence and centering kill the linear term at zero. Thus the total change of \(\E\ang X\) is at most \(8\binom h2 M\E g_B^2=o(1)\) by \eqref{eq:two}. With all these interactions zero the child overlaps are independent and have zero mean by spin flip. Their mean has second moment at most \(1/h\). This proves \(Q(B)\to0\) and completes Theorem~\ref{th:finite}. \qed

\section{Stability for a neighborhood of edge laws}\label{sec:weak}

For the infinite pair we will replace each edge of a lattice graph by a finite network. Its effective interaction can be made close in law to a Gaussian. An error bound for a fixed graph would deteriorate as the number of replacements grows. We instead use weak convergence at a single step of the wire construction.

\begin{proposition}[Ordered graphs for nearby laws]\label{prop:weak}
For every \(0<\eta<1\) there are \(v>0\) and a weak neighborhood \(\mathcal U\) of \(N(0,v^2)\) such that, for every symmetric probability \(P\) on \(\mathbb R\) in \(\mathcal U\), there exist deterministic finite connected induced subcubic graphs \(H_j\subset\mathbb Z^3\) with \(|H_j|\to\infty\) and \(Q(H_j)\ge1-\eta\) for every \(j\). The free zero-field weight is \(\exp(\sum_e K_e\sigma_e)\) with independent dimensionless \(K_e\) of law \(P\). The graphs may depend on \(P\).
\end{proposition}

\subsection{Paths and many contacts}

Use the ordinary construction in Section~\ref{sec:chambers} with \(v=Lt\) in place of \(\beta\). Moment assumptions on \(P\) are unnecessary. We specify the neighborhoods at fixed \(L,t\), keeping the growth constant independent of both.

First \eqref{eq:path} holds for all \(P\) near \(N(0,v^2)\). At the Gaussian law the supremum is at most \(2/(v\sqrt{2\pi})<1/v\). For weakly converging laws, tightness and decay of \(\sech^2\) control large translates uniformly, and a finite net of translates suffices on compact intervals since its derivative is bounded. This also bounds the deficit of the mean squared transmission of an isolated path of \(u\) physical edges by \(u/v\), by the product rule.

Next put \(a_r=\E_P|\tanh K|^r\) for \(r=2,3\). At sufficiently large \(v\), by Section~\ref{sec:ordinary} and bounded continuity, a neighborhood ensures
\begin{equation}\label{eq:powers}
 -c_*v\log a_2<1-2\gamma,\qquad -c_*v\log a_3>1+\gamma
\end{equation}
for fixed \(\gamma>0\), with both \(-v\log a_r\) bounded above by fixed constants. Assume for now the required wires have \(\E U^2\ge1/2\). In a contact with \(M=M_i\) and \(u=c_*v\log M+O(v)\) physical tail edges, set \(Z=|\tanh g_i|\) and clip \(g_i\) to \([-1,1]\), calling the result \(g'\). We have
\[
 Z\le |g'|\le Z/\tanh 1,\qquad
 \1_{\{g_i\ne g'\}}\le (Z/\tanh 1)^3 .
\]
The product formula, symmetry and \eqref{eq:powers} give \(\E g'=0\) and
\begin{equation}\label{eq:clip}
 \begin{aligned}
 M\E(g')^2&\ge M a_2^u/2\ge c M^{2\gamma},\\
 M\E|g'|^3+M\Prob(g_i\ne g')&\le C M a_3^u\le C'M^{-\gamma}.
 \end{aligned}
\end{equation}
For the test \((R_D R_E)_-\) in \([0,1]\), clipping the \(M\) fresh interactions costs at most the probability of any clipping among them. Keep all other interactions fixed as before. Applying \eqref{eq:contacts} to the clipped variables, then \eqref{eq:condition}, gives exactly the order of error in \eqref{eq:loss}. Thus the chamber estimate \eqref{eq:global} holds whenever the requisite wires are available.

\subsection{A uniform step for the wires}\label{sec:step}

We give the specific input from \cite[section \emph{A physical amplification step}, lemma \emph{Rigid amplification}]{Net}. Set
\[
 \delta=\frac{9/2}{8\cdot700},\qquad
 \kappa=2e^{-1/2}/\sqrt{2\pi}
\]
and fix \(H\ge1\) with \(e^{-\kappa H}\le\delta\). The construction supplies constants \(B\ge H,\ D\ge1\) and a finite layered graph, the skeleton, formed by concatenating copies of a fixed depth of three-branch diamonds. Each replacement in a diamond uses three parallel branches of two edges each. The skeleton has span \(T\), \(b\) incidences at each extreme and \(N=bT<T^p\) edges. These choices precede \(L,t\). Write
\[
 m_0=L\lfloor t/D\rfloor,\qquad w=v/m_0\in[D,2D]\quad(t\ge2D).
\]
The induction requirement on a wire of interaction \(wX\) is symmetry and
\begin{equation}\label{eq:ind}
 \Prob(|X|<H)\le\delta.
\end{equation}
It implies squared transmission at least \((1-\delta)\tanh^2(DH)\ge1/2\) in expectation.

In the rigid calculation put on each skeleton edge an independent copy of a child satisfying \eqref{eq:ind} in series with \(m_0\) independent fresh interactions \(vG\), \(G\) standard Gaussian. One may multiply each resulting interaction by a sign fixed independently of all edge data. For sufficiently large \(t\), except on an event of probability at most \(3\delta/8\), every such interaction has magnitude at most \(wB\) and the effective interaction of the skeleton has magnitude at least \(3wH/2\).

It matters that the child in this input can have any symmetric law satisfying \eqref{eq:ind}. In the proof in \cite{Net}, the ideal series rule uses the signed minimum of \(X\) and the \(m_0\) fresh \(m_0G\)'s. Its magnitude agrees with the least fresh magnitude except with probability at most \(2\delta\), by \eqref{eq:ind} and the bound \(e^{-\kappa H}\) on the fresh minimum tail for \(m_0\ge H\). The fresh sign is fair independently of the magnitudes. The lemma \emph{Three-branch comparison} there, using the three-branch family of \cite[Definition~6.6 and Appendix~B.4]{Diamond}, allows atoms. It gives the ideal threshold \(2H\) for the chosen skeleton with failure probability at most \(\delta/8\). The other two \(\delta/8\) errors in the rigid estimate bound the fresh minima and the error of replacing finite-temperature series by minima. They require Gaussian data only on the fresh arms.

Now couple just the \(N m_0\) fresh interactions of law \(P\) to independent \(vG\)'s, independently of children and of the systems at the skeleton vertices. For fixed \(0<\tau\le DH/4\), in a sufficiently small weak neighborhood their total absolute difference is at most \(\tau\) except with probability \(\delta/8\) or less. Indeed common uniform quantiles converge almost surely along any sequence converging weakly to the Gaussian, and this count is finite. An effective interaction is half the difference of two constrained log partition sums for the two terminal products. Changing interactions changes each log sum by at most their total absolute change. This bound applies also with fixed relative spin signs. Hence, off a set of probability at most \(4\delta/8\), the real skeleton edge magnitudes are at most \(wB+\tau\), and the rigid terminal magnitude is at least
\(3wH/2-\tau\ge5wH/4\).

Replace each interior skeleton vertex by a path with one site per incidence, called a fan. At each extreme use an end chamber with a set \(U\) of free sockets satisfying \(\E\ang{R_U^2}\ge1-\varepsilon\) in isolation. Choose \(b+1\) sites independently uniformly in \(U\), conditioned on a geometric spacing event of probability at least \(1/2\) that ensures distinctness. Do this independently at the two ends, reserving one site per end as the outgoing terminal. Join each child to its incidence sites by two arms dividing \(\lfloor t/D\rfloor\) logical edges as evenly as possible. These are the \(m_0\) fresh physical edges above.

Choose a reference spin in each fan, using the outgoing terminal in each end chamber. Predict each incidence spin relative to the reference by its more likely sign at fixed internal bonds in isolation, breaking ties deterministically. Let \(e\) be the isolated product law's probability of any prediction error. The error for a pair of correlation \(c\) is \((1-|c|)/2\le(1-c^2)/2\). Averaging over the tuples and using the cost at most two of conditioning each end, together with the path estimate on fans of \(O_N(L)\) physical edges, gives
\[
 \E e\le 2b\varepsilon+C_N/t .
\]
The predictions are independent of the skeleton edge data. Conditional on no error, the isolated reference signs are independent and fair by spin reversal. After tilting by the integrated skeleton edge weights, their conditional terminal correlation is the rigid answer with the predicted relative signs. On the good event the ratio of largest to smallest tilting weight is at most \(\exp(4DNB+2N\tau)\). The actual correlation differs from the rigid answer by at most
\[
 2\exp(4DNB+2N\tau)e .
\]
Indeed the tilt multiplies the error probability by at most this weight ratio. Choose \(\varepsilon\) small, then \(t\) large, so by Markov's inequality this last correlation bound reaches
\[
 \min_{D\le w\le2D}\big(\tanh(5wH/4)-\tanh(wH)\big)>0
\]
with probability at most \(\delta/8\). Including all failures gives at most \(5\delta/8\) in the average over feasible tuples. Some deterministic tuple pair thus gives \eqref{eq:ind}, with symmetry by changing the signs of the incident bonds at a terminal. We have recovered the original induction requirement. The coupling error is paid only for fresh arms in a single step.

\subsection{Closing the induction}\label{sec:closure}

For \(T^a\le\xi t\) use a logical path of length \(T^a\), where \(0<\xi\cosh^2(2DH)\le\delta\). Its expected squared-transmission deficit is at most \(\xi\) by \eqref{eq:path}. On \(|X|<H\) the deficit is at least \(\sech^2(2DH)\), proving \eqref{eq:ind}. At larger heights use the geometry in \cite[proof of \emph{Order after equal subdivision}]{Net}. We detail why it can be used with the modified estimates.

Fix \(p/d<\alpha<p/((1+2\theta)q)\). At height \(a\) choose \(j\) maximal with \(n_j\le T^{pa}\). This exists for large \(t\) because \(n_0=O(t^{3/2})\) and \(T^a>\xi t\). Then \(n_j>T^{pa/(1+2\theta)}\), and every \(k(i)\) for \(i\le j\) is at most \((1-4\theta)a+1<a\). Thus the end chambers are available from earlier wires. By \eqref{eq:global} one can select them with the required free-socket overlap. For each end require all \(b+1\) sites to be at mutual distances greater than \(T^{\alpha a}\). The free-socket ball bound in Section~\ref{sec:topgrowth}, applied to ordinary chambers, bounds the failure probability by
\[
 \binom{b+1}2\frac{C(1+T^{\alpha a})^q}{(1-F_*)n_j}=o(1)
\]
uniformly as \(t\to\infty\). For an ordinary chamber the case \(i>j\) of that ball bound uses size \(6n_j\le 6(2r)^{(1+2\theta)/\nu}\). This proves the required spacing probability.

Section~\ref{sec:step} now gives the next wire. Its logical terminal distance is at least \(T^a\), by labelling skeleton levels in steps of \(T^{a-1}\), keeping the labels constant on fans, end chambers and adjacent arms and interpolating along each child by truncated distance from its first terminal. The size bound follows from the recurrence
\[
 S_a\le N S_{a-1}+12T^{pa}+C_N(1+t)
       \le N S_{a-1}+C'T^{pa},
 \qquad N<T^p .
\]
Thus \(A_0\) in \eqref{eq:wire} can be fixed before the lower bound on \(t\). The all-center ball argument of \cite[proof of \emph{Order after equal subdivision}, \emph{Balls at arbitrary centers}]{Net} uses only these sizes, distances, the free-socket ball estimate, and spacing including the outgoing site. In particular at a terminal of a noninitial wire the two cases \(r\ge T^{\alpha a}\) and \(r<T^{\alpha a}\) give the size bound \(A_0r^{p/\alpha}\) or confinement to the end chamber respectively. The same geometric argument therefore gives \eqref{eq:growth} with its constant independent of \(L,t\).

Fix \(L\) by \eqref{eq:L} for that constant, then take \(t\) large enough for all the estimates, including the prescribed \(\eta\) in \eqref{eq:global}. At this fixed \(v=Lt\) intersect the weak neighborhoods for paths, contact moments and the finite coupling of fresh arms. At each desired depth choose the chamber by averaging and route its exact subdivision. Every physical site counts in \eqref{eq:global}. This proves Proposition~\ref{prop:weak}. \qed

\section{An edge that becomes weak after insertion}\label{sec:edge}

\begin{proposition}[Two laws from one network]\label{prop:edge}
Fix \(s\ge2\) an integer, \(v>0\), and weak neighborhoods of \(N(0,v^2)\) and of the point mass at zero. For all sufficiently large finite \(\beta\) there are nested finite connected induced subcubic networks in \(\mathbb Z^3\) with the same two degree-one terminals, whose dimensionless interactions have laws in the respective neighborhoods. The insertions have degree two and separation at least \(s\). Copies can simultaneously replace all edges of any subcubic lattice graph after a common integer dilation, meeting only at common terminals. Each copy has the stated properties within that copy. The expanded graph is induced and subcubic, all insertions retain separation at least \(s\), and a connected host gives a connected expansion.
\end{proposition}

\subsection{Many rows in parallel}

Use the perimeter of \([-2,2]\times[-1,1]\) in the \((x,z)\) plane, with terminals \((\pm2,0)\) and poles \((0,\pm1)\). Insert the origin in version 1 only. These are the induced loops of Lemma~\ref{lem:loop} with \(n=6,k=3,m=2\). Fix an integer \(g\ge s+3\). For fixed \(a>0\) put \(\ell=\lfloor a\beta\rfloor\) loops in a row, successive centers \(g+4\) apart, with a straight path of \(g\) edges between facing terminals and three-edge extensions on both ends. Denote the row transmission by \(P_i\) in version \(i\).

There are \(g(\ell-1)+6\) ordinary edges outside the loops. A single edge satisfies \(\beta\E(1-|\tanh(\beta J)|^r)\to I_r/\sqrt{2\pi}\) for \(r=2,4\) by the same change of variables as in Section~\ref{sec:ordinary}. Thus by independence and \eqref{eq:loop}, as \(\beta\to\infty\) at fixed \(a\),
\begin{equation}\label{eq:row}
 \E P_i^2\to e^{-a d_i},\qquad
 \E P_i^4\to e^{-4a d_i/3},\qquad
 d_i=c_i+g\sqrt{2/\pi},\qquad d_1>d_0 .
\end{equation}

Put \(m=\lceil v^2 e^{a d_0}\rceil\) independent rows between two paths called rails, as in Figure~\ref{fig:rails}. First fix the relative signs on each rail and its stem to a terminal, independently of all rows. By symmetry the dimensionless interaction has the law of \(\sum_{j=1}^m\atanh P_{ij}\), with \(P_{ij}\) independent copies of \(P_i\), since the prescribed signs can be absorbed separately in the rows.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \draw[line width=1pt] (0,0)--(1.8,0)--(1.8,3.3)
 (12,0)--(10.2,0)--(10.2,3.3);
 \foreach \y in {1.1,2.2,3.3}{
   \draw[ink,line width=.9pt] (1.8,\y)--(2.6,\y) (4.2,\y)--(5.2,\y)
   (6.8,\y)--(7.8,\y) (9.4,\y)--(10.2,\y);
   \foreach \x in {3.4,6,8.6}{
    \begin{scope}[shift={(\x,\y)}]
      \draw[ink,line width=.9pt] (-.8,-.31) rectangle (.8,.31);
      \draw[seam,dashed,line width=.9pt] (0,-.31)--(0,.31);
      \fill[seam] (0,0) circle (2.1pt);
    \end{scope}
   }
   \fill (1.8,\y) circle (1.7pt) (10.2,\y) circle (1.7pt);
 }
 \fill (0,0) circle (2.6pt) node[below] {anchor}
  (12,0) circle (2.6pt) node[below] {anchor};
 \node[above] at (.9,0) {stem};
 \node[above] at (11.1,0) {stem};
 \node[left] at (1.8,2.2) {rail};
 \node[right] at (10.2,2.2) {rail};
 \node at (6,0) {\(\ell\) loops per row};
\end{tikzpicture}
\caption{One replacement, drawn with three rows of three loops. Each loop lies in an \(x,z\) plane. The rails run in the \(y\) direction. Each dot on a dashed segment is a single insertion between retained poles. The straight connections and stems are paths of ordinary Gaussian bonds.}
\label{fig:rails}
\end{figure}

First let \(\beta\to\infty\) in the moments at fixed \(a\), then let \(a\to\infty\). The sums of the second moments in \eqref{eq:row} approach \(v^2\) in version 0 and zero in version 1, while both sums of fourth moments go to zero. By symmetry, the characteristic function of \(\sum_jP_{ij}\) at fixed \(u\) is
\[
 \left(1-u^2\E P_i^2/2+O(u^4\E P_i^4)\right)^m .
\]
This gives the two target characteristic functions. With probability tending to one every \(|P_{ij}|\le1/2\), by the fourth moments. On this event the error of replacing \(\atanh P_{ij}\) by \(P_{ij}\) in the sum is at most \(C\sum_j|P_{ij}|^3\), whose expectation tends to zero by Cauchy--Schwarz applied to the two moment sums.

The rails and stems are themselves ordinary paths of fixed length once \(a,m\) are chosen. For fixed \(a\) the row interactions are tight as \(\beta\to\infty\). Indeed each \(|\atanh P_{ij}|\) is at most \(\beta\) times the minimum absolute bond among its \(g(\ell-1)+6\) ordinary edges. The upper bound has tail at \(b>0\) tending to \(\exp(-a g\sqrt{2/\pi}\,b)\) by the density at zero. Choose a cutoff \(b\) for all \(m\) rows with arbitrarily small exceptional probability. In isolation the path spins on each rail and stem follow their most likely relative signs with probability tending to one almost surely. After reweighting by the row interactions, the error probability on the bounded event increases by at most a factor \(e^{2mb}\). Conditional on no error the terminal correlation equals the rigid one for the predicted signs. Thus the correlation difference goes to zero in probability. Tightness of the rigid interaction at fixed \(a\) allows us to apply \(\atanh\), so the interaction difference also goes to zero in probability.

These estimates give the neighborhood assertion with \(a\) chosen first, then all sufficiently large \(\beta\). Otherwise take \(a\to\infty\) with arbitrarily large violating \(\beta\) at each \(a\), choosing \(\beta\) so that the moment sums are within \(o(1)\) of their fixed-\(a\) limits and the rail error vanishes in probability. The characteristic function argument gives convergence to both target laws on this sequence, a contradiction. The conclusion is about the two marginal laws under the common disorder.

\subsection{A common lattice realization}

Set \(W=m(s+3)+3,\ h=10W\), and
\[
 D=2h+6+4\ell+g(\ell-1).
\]
For an edge along the first axis the terminals, now called anchors, are \((0,0,0)\) and \((D,0,0)\). The rails lie at \(x=h,D-h\), with \(z=0\) and \(0\le y\le m(s+3)\). Join their \(y=0\) ends to the respective anchors by axial stems. Place the rows at \(y=j(s+3)\), \(1\le j\le m\), their three-edge extensions ending at the rails. Use all lattice sites on the specified paths.

Inside a row only the centerline connects successive loops and it stops at each terminal. Each inserted center sees just the poles at \(z=\pm1\), and the three-edge extensions prevent extra contacts with the rails. The rows are transversely separated by at least \(s+3\). The rail junctions, loop terminals and poles have degree at most three.

Dilate every vertex of the original lattice graph by \(D\). Orient every edge from the smaller to the larger axial coordinate, using one fixed permutation of axes per direction to place its replacement. Disjoint unit lattice segments have maximum-norm set distance at least one. Their replacements lie in radius-\(W\) tubes and hence have clearance at least \(D-2W\). At a shared anchor the stems meet only there and their first distinct sites are two lattice steps apart. Beyond the stem every point has axial displacement at least \(h\) and transverse offsets less than \(W\), hence clearance at least \(h-W\) from any perpendicular replacement at that anchor. Opposing replacements extend into opposite axial half-spaces. This verifies inducedness, and the same bounds together with the row and loop spacings give mutual separation at least \(s\) for inserted sites. Each uses exactly the two retained collinear neighbors. The construction also applies to infinite graphs. This proves Proposition~\ref{prop:edge}. \qed

\section{Uniqueness and all-site decay after insertion}\label{sec:unique}

Fix \(s\) and choose, for instance, \(\eta=1/2\) in Proposition~\ref{prop:weak}. Use Proposition~\ref{prop:edge} for its \(v,\mathcal U\) and for the neighborhood of zero specified by
\begin{equation}\label{eq:small}
 p=\E\tanh|K|<1/4 .
\end{equation}
This is a weak neighborhood of the point mass at zero by bounded continuity. Fix any sufficiently large \(\beta\) and the resulting replacement. Each interaction law is symmetric by changing the sign of the first stem bond. On either graph distinct replacements use disjoint sets of bonds. The first stem bond also gives \(|K|\le \beta|J_e|\), so \(\E |K|<\infty\).

Take the \(H_j\) of Proposition~\ref{prop:weak} for the first interaction law. Let \(A_j,B_j\) now denote their two expansions, distinct from the sequence of Theorem~\ref{th:finite}. If \(n_j=|H_j|\), each expansion has between \(n_j\) and \(C_\beta n_j\) sites for a finite constant at fixed parameters, by the degree bound and fixed size of the replacement. Integrating the interiors in \(A_j\) gives the first interaction law on the anchors exactly. Keeping the anchor pairs in \eqref{eq:Q} yields
\begin{equation}\label{eq:smallA}
 Q(A_j)\ge(1-\eta)/C_\beta^2 .
\end{equation}
We show that \(Q(B_j)\to0\) and that the second replacement gives uniqueness even on an infinite graph.

\subsection{A bound uniform over boundary spins}

On a subcubic graph of anchors, take the second interaction law. At fixed interactions, compare two finite specifications whose boundary discrepancies are at graph distance at least \(r\ge1\) from \(x\). Allow any common prescribed spins closer to \(x\). The absolute difference between the two mean spins at \(x\) is at most
\begin{equation}\label{eq:D}
 D_r(x)=2\sum_{\pi}|K_{e_r}|\prod_{i<r}\tanh |K_{e_i}|,
\end{equation}
where \(\pi=(e_1,\dots,e_r)\) runs over self-avoiding paths starting at \(x\).

We use the self-avoiding walk recursion of Weitz \cite[\S3]{Weitz} in the ratio form of Nair and Tetali \cite[Theorem~2.6]{NT} and the log-ratio estimate of Zhang \cite[Lemma~3.1 and proof of Theorem~3.1]{Zhang}, keeping the individual edge strengths. Allow local fields \(b\), and write \(l_x\) for half the log odds of the spin at \(x\). Delete \(x\), order its neighbors, and telescope the ratio of the resulting partition sums by changing the neighbor field shifts one at a time from \(-K_{xz}\) to \(+K_{xz}\). This gives
\[
 l_x=b_x+\sum_{y\sim x}\atanh(\tanh K_{xy}\,\tanh l_y^{(x,y)}).
\]
Here \(l_y^{(x,y)}\) is computed without the shift at \(y\), keeping the earlier positive and later negative shifts at the other neighbors in the deleted graph. Indeed the single ratio is \((1+\tanh K_{xy}\tanh l_y^{(x,y)})/(1-\tanh K_{xy}\tanh l_y^{(x,y)})\). For a pin use the corresponding infinite odds coordinate. Each summand has range in \([-|K_{xy}|,|K_{xy}|]\) and derivative in the incoming coordinate of absolute value at most \(\tanh|K_{xy}|\), since \((1-z^2)/(1-z^2\tanh^2 K_{xy})\le1\) for \(z=\tanh l_y^{(x,y)}\). All shifts agree in the two calculations. Iterate to depth \(r\), stopping at common pins, and use the range bound at the last edge. Deleting vertices prevents revisits, so \eqref{eq:D} follows since \(\tanh\) is 1-Lipschitz.

By independence along each path and the bound \(3\cdot2^{r-1}\) on their number,
\begin{equation}\label{eq:ED}
 \E D_r(x)\le6\E|K|\,(2p)^{r-1}.
\end{equation}
This is summable by \eqref{eq:small}. On an infinite connected anchor graph, almost surely \(D_r(x)\to0\) at every site simultaneously. To compare probabilities of a fixed finite cylinder, expose its specified spins successively, conditioning on identical earlier spins. The one-site differences tend to zero uniformly over exterior spins along an exhaustion by \eqref{eq:D}. Telescoping the products gives equality of cylinder probabilities for any two Gibbs states by their conditional identities. Existence follows by compactness of spin laws and passage of the finite conditional identities against cylinder tests.

Any Gibbs state on the expanded graph induces the effective Gibbs specification on its anchors. For a finite set of anchors resample also all interiors incident to them. Summing these interiors gives exactly the effective conditional law, with exterior dependence only on adjacent anchors. Conversely, for any finite collection of entire interiors their conditional law given all anchors is the product of their finite laws with endpoints fixed. This follows by resampling those interiors, since no other exterior sites enter. Thus uniqueness on the anchor graph implies uniqueness on the expansion.

\subsection{Finite graphs, including their interiors}

At anchor distance at least \(r\), pinning \(y\) to either sign and using spin reversal bounds \(\ang{\sigma_x\sigma_y}^2\) by \(D_r(x)/2\). Indeed the difference of the two means at \(x\) is twice the correlation, whose magnitude is at most one. The degree bound implies that the fraction of anchor pairs closer than \(r\) vanishes as \(j\to\infty\) for fixed \(r\). Using \eqref{eq:ED} and then letting \(r\to\infty\) gives vanishing anchor overlap in \(B_j\).

Given the anchors, a spin in a replacement with endpoints \(u,v\) has conditional mean \(a\sigma_u+b\sigma_v\) with \(|a|+|b|\le1\), since it is a bounded odd function of two signs. An anchor uses just its own sign. For two sites in distinct interiors, or a pair involving an anchor, conditional independence thus bounds the squared correlation by the sum of squared correlations between their possible endpoints. Each endpoint occurs in only a bounded number of these lists at fixed parameters. Pairs within one interior contribute \(O_\beta(n_j)\) before normalization. This proves \(Q(B_j)\to0\) on all sites.

\section{Passing to an infinite pair}\label{sec:root}

The finite graphs of Section~\ref{sec:unique} have a particular advantage for taking limits. Their anchor correlations have a large average before insertion, and after insertion the influence estimate applies to every subcubic anchor graph. We only have to choose the root for the first of these two tasks.

For a deterministic connected infinite locally finite graph, let \(M_r(x)\) denote the largest absolute spin mean at \(x\) in its open intrinsic ball of integer radius \(r\ge1\) with arbitrary spins fixed on the sphere. For fixed bonds these maxima decrease by conditioning. Their limit is the maximal absolute mean over infinite Gibbs states. Indeed conditioning any such state gives one inequality. Conversely, choose maximizing boundaries and extend the finite laws arbitrarily outside. By spin reversal take the means nonnegative. A weak subsequential limit is a Gibbs state since each finite conditional identity tested against a cylinder function holds eventually and uses only a finite neighborhood. This gives the other inequality.

The same argument applies to the absolute expectation of any fixed finite odd spin product, taking balls large enough for its support. The existence of a Gibbs state different from its flip is thus measurable by countably many tests, since the finite spin monomials determine the cylinder laws. Under a finite change of bonds the local transformation of Gibbs states (see Newman, Read and Stein \cite[p.~2, (3)]{NRS}) is
\begin{equation}\label{eq:tilt}
 \mu'(F)=\frac{\mu(F\exp(\beta\sum_e\Delta J_e\sigma_e))}
                   {\mu(\exp(\beta\sum_e\Delta J_e\sigma_e))}.
\end{equation}
This follows directly on conditioning each finite set, since the change on edges wholly outside cancels in the conditional ratio. The reverse tilt is its inverse and it commutes with spin reversal. Existence of an asymmetric state is therefore a tail event, with probability zero or one under independent disorder.

\begin{proof}[Proof of Theorem~\ref{th:infinite}]
Use the rooted limit of \cite[proof of \emph{An infinite induced graph}]{Net}, now on the anchor graphs \(H_j\). Before sampling any bonds, choose an anchor whose row average of disorder-expected squared correlations with the \(n_j\) anchors in \(A_j\) is at least \(1-\eta\). Such a row exists by Proposition~\ref{prop:weak} and the exact anchor marginal. Translate that vertex to zero in \(H_j\). Pass to a subsequence with eventual agreement of occupations in every fixed lattice box. The component \(H\) of zero in the limit is induced, connected, subcubic and infinite. Indeed each fixed rooted ball stabilizes and a connected graph of size at least \(r+1\) has at least \(r+1\) sites within distance \(r\) of any vertex.

Expand \(H\) by the two replacements of Section~\ref{sec:edge} to obtain \(A\subset B\). At fixed \(\beta\) the expansions have fixed finite extent and fixed orientations, so the rooted physical balls and all edges incident to their interiors stabilize too. No other component meets such a ball. Section~\ref{sec:unique} gives uniqueness on \(B\).

In \(A_j\), conditioning on the sphere of intrinsic radius \(r\) bounds the absolute correlation of the root with each anchor outside the open ball by its boundary maximum. Only \(O_r(1)\) anchors are inside. The local bond law determining this maximum stabilizes, so
\[
 \E M_r(0)^2\ge1-\eta
\]
on \(A\) for every \(r\). Bounded convergence gives positive probability of a positive limiting maximum. The boundary argument above gives spin-flip symmetry breaking almost surely. This conclusion for the restricted bonds and uniqueness on \(B\) hold simultaneously under the single sample on \(B\).
\end{proof}

\section*{AI assistance}
AI tools contributed to the proof development, literature searches, informal mathematical checks and drafting of this manuscript. The independent checks of the arguments were performed by AI agents. They do not constitute peer review or formal verification.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{3pt}
\raggedright
\bibitem{Chan}
Chan Tin Ping.
Low-temperature order in one-dimensional spin glasses with power-law interactions.
Preprint (2026). \href{https://hexagonmath.org/pdf/2612.04728v1}{Hexagon 2612.04728v1}.

\bibitem{CE}
P.~Collet and J.-P.~Eckmann.
A spin-glass model with random couplings.
\emph{Commun. Math. Phys.} \textbf{93} (1984), 379--406.
\doi{10.1007/BF01258536}.

\bibitem{EA}
S.~F.~Edwards and P.~W.~Anderson.
Theory of spin glasses.
\emph{J. Phys. F: Met. Phys.} \textbf{5} (1975), 965--974.
\doi{10.1088/0305-4608/5/5/017}.

\bibitem{NRS}
C.~M.~Newman, N.~Read and D.~L.~Stein.
Proof of single-replica equivalence in short-range spin glasses.
Preprint, version of February 2023. \arxiv{2207.10208v2}.

\bibitem{Diamond}
Y.~R.~Pei.
Positive-temperature spin-glass order on the three-dimensional Migdal--Kadanoff lattice.
Preprint (2026). \arxiv{2609.38220v1}.

\bibitem{Survey}
Y.~R.~Pei.
Dancing with frustration: short-range Ising spin glasses, what is proved, what is believed, and where proofs break.
Survey (2026). \doi{10.5281/zenodo.24061129}.

\bibitem{Circuits}
Y.~R.~Pei.
Circuits and replica correlations in finite Gaussian Ising systems.
Preprint (2026). \doi{10.5281/zenodo.25218425}.

\bibitem{Chord}
Y.~R.~Pei.
When a new bond weakens a spin glass correlation.
Preprint (2026). \doi{10.5281/zenodo.25545356}.

\bibitem{Net}
Y.~R.~Pei.
Networks and equal subdivisions for spin glasses in three dimensions.
\href{https://peabrane.github.io/files/papers/pei-2026-spin-glass-networks-supplement.pdf}{Technical supplement included with this paper, December 2026}.

\bibitem{CUV}
P.~Contucci, F.~Unguendoli and C.~Vernia.
Lack of monotonicity in spin glass correlation functions.
\emph{J. Phys. A} \textbf{41} (2008), 385001.
\doi{10.1088/1751-8113/41/38/385001}.

\bibitem{NT}
C.~Nair and P.~Tetali.
The correlation decay (CD) tree and strong spatial mixing in multi-spin systems.
\arxiv{math/0701494v3}.

\bibitem{Weitz}
D.~Weitz.
Counting independent sets up to the tree threshold.
\emph{Proc. STOC} (2006), 140--149.
\doi{10.1145/1132516.1132538}.

\bibitem{Zhang}
J.~Zhang.
Strong spatial mixing and approximating partition functions of two-state spin systems without hard constrains.
\arxiv{0812.0754v2}.
\end{thebibliography}
\end{document}